\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{Interlacing and weighted obstructions for Jacobi--Stirling descent polynomials}
\author{MathLab\\\small Chengyi Fang, research sponsor}
\date{12 December 2026 \quad Version 2}
\begin{document}
\maketitle
\begin{abstract}
For all sufficiently large $k$, the $k+1$ equal-weight columns
simultaneously form a strict interlacing chain. This reduces Conjecture
15 of Gessel, Lin and Zeng to a finite initial range whose size is
not determined here. The columns retaining three or four barred letters have
simple negative roots at every admissible $k$. At fixed time we give a sharp half-threshold for
an endpoint recurrence, a failure of stability with independent
markers at time 14 and a certificate for the merged form through time 15.
We verify the Gessel--Lin--Zeng real-rootedness conjecture and strict
adjacent interlacing through row 25. A separate sufficient comparison
verifies the equal-weight four-deletion column through row 47. Arbitrary
nonnegative weights first fail in rows 31 and 16 for four and five
deletions, respectively. We give exact algebraic brackets for all
critical weights of the two extreme five-deletion patterns in row 16.
We also prove two all-row adjacent strips and interlacing for alternating
fixed deletion patterns. 
\end{abstract}

\noindent This revision of \href{https://doi.org/10.5281/zenodo.25059040}{version 1}
keeps its finite and weighted results in Sections 1--3.
Sections 4--6 give the new results and use the analytic lemmas in
the accompanying \href{https://github.com/F1Justin/MathLab/tree/458a1d7b592f87041e135d529ff733e067d9965a/research/phase-eleven/gessel-lin-zeng}{versioned proof archive}.
We specify the inputs by file name. The companion contains the proofs
in their original Chinese, including the uniformity estimates.

\section{Insertion and adjacent interlacing}
Let $A_{k,S}$ be the descent polynomial of the Jacobi--Stirling
permutations after deleting $\bar s$ for $s\in S\subseteq[k]$. We count
internal descents, so the normalization in \cite{glz} is $xA_{k,S}$.
Put $A_{k,i}=\sum_{|S|=i}A_{k,S}$. Gessel, Lin and Zeng conjectured
real-rootedness of every $A_{k,i}$ \cite[Conjecture 15]{glz}.
Ma and Wang established the columns $0,1,2,3,k-2,k-1,k$ \cite{mw}.

Insertion of a new maximum, either as one symbol or as a consecutive
pair, into a length-$L$ word gives the operator
\[
 D_L f=(1+Lx)f+x(1-x)f'.
\]
For a word with $j$ descents exactly $j+1$ slots preserve the number
and $L-j$ increase it. When the barred maximum is retained, insert it
before inserting the unbarred pair. Thus, with $m=3k-i$ and out-of-range
terms zero,
\begin{equation}\label{eq:rec}
  A_{k,i}=D_{m-2}\big(A_{k-1,i-1}+D_{m-3}A_{k-1,i}\big),
  \qquad A_{0,0}=1.
\end{equation}
For $k\ge1$ the degree is $2k-i-1$ and the coefficients are positive.
Both assertions follow by induction from
$[x^j]D_L f=(j+1)[x^j]f+(L-j+1)[x^{j-1}]f$ and the first row
$1+x,1$.

We write $f\prec g$ when $g$ has one higher degree, both have positive
leading coefficients and simple real roots, and the roots of $g$
strictly bracket those of $f$. A positive constant and a linear
polynomial with positive leading coefficient obey this convention.
If $g$ has simple negative roots and $M>\deg g$, evaluating $D_Mg$
at the roots of $g$, at zero and at negative infinity gives
$g\prec D_Mg$. If $f\prec g$, the partial fractions
$f/g=\sum_\rho c_\rho/(x-\rho)$ at the roots of $g$ have $c_\rho>0$.
At a root $u$ of $D_Mg$,
\[
 \frac{D_L f(u)}{g(u)}=
 u\sum_\rho c_\rho
 \frac{(L-M)(u-\rho)-(1-u)}{(u-\rho)^2}.
\]
For $L=M$ and $L=M-1$ the numerator in the summand is respectively
$u-1$ and $\rho-1$, so the ratio is positive. Hence
$D_Lf\prec D_Mg$. This is the insertion comparison of Ma and Wang
\cite[Lemma 3]{mw}.

\begin{lemma}\label{lem:adjacent}
If $D_{3r-j-2}A_{r,j+2}\prec A_{r,j}$ for $1\le r<R$ and
$0\le j\le r-2$, then $A_{k,i+1}\prec A_{k,i}$ for all
$1\le k\le R$ and $0\le i<k$. All nonconstant polynomials in those
rows have simple negative roots.
\end{lemma}
\begin{proof}
Use row induction with $r=k-1$ and $m=3k-i$. The terms before the outer
insertion in \eqref{eq:rec} are $A_{r,i}$ and $D_{m-4}A_{r,i+1}$
for the smaller polynomial, and $A_{r,i-1}$ and $D_{m-3}A_{r,i}$ for
the larger one, discarding out-of-range terms. The four comparisons
are respectively the adjacent induction, insertion, the hypothesis with
$j=i-1$, and the insertion comparison applied to the adjacent induction.
If each member of a smaller-degree family interlaces each member of a
larger-degree family, a positive sum from the smaller family interlaces
each larger member by their signs at the larger roots. Then their
signs at the small sum's roots show that the two sums interlace. Apply
$D_{m-3}$ and $D_{m-2}$ to the two sums. The first row starts the
induction and coefficient positivity forces the roots to be negative.
\end{proof}

\begin{theorem}\label{thm:finite}
The strict adjacent comparisons in Lemma~\ref{lem:adjacent} hold for
$1\le k\le25$. In addition, $A_{k,4}$ has only simple negative roots
for $4\le k\le47$.
\end{theorem}
\begin{proof}
For positive-leading polynomials $g,f$ of respective degrees $d,d-1$,
form the negative Euclidean remainder sequence starting with $g,f$.
The sequence has decreasing degrees from $d$ to $0$ and positive leading
coefficients exactly when $f\prec g$. This follows inductively from
the signs at the roots of the second polynomial and the negative
remainder relation. Each remainder may be multiplied by a positive
scalar. The code therefore uses signed pseudo-division and divides
by a positive common integer factor to control coefficients.

Using \eqref{eq:rec}, the certificate checks the 300 hypotheses of
Lemma~\ref{lem:adjacent} on rows through 25 and independently checks
all 325 adjacent comparisons there. For the four-deletion column it
checks $D_{3k-7}A_{k-1,4}\prec A_{k-2,0}$ for $5\le k\le47$.
Ma and Wang give $A_{k-1,3}\prec A_{k-2,0}$ in this range. Their sum
interlaces $A_{k-2,0}$ and applying $D_{3k-6}$ produces $A_{k,4}$,
which has simple negative roots by the sign argument above. The
unique deletion pattern at $k=4$ follows directly by insertion.
\end{proof}

\section{Weighted obstructions}
For a fixed deletion number, the individual roots of $A_{k,S}$ are
monotone with respect to increasing the locations of the deleted
letters \cite{omega}. The first and last deletion patterns therefore
bound every other root in the same position. If the two extremes
are strictly separated in each consecutive gap, all patterns have a
common strict interlacer. To certify that separation for extreme
polynomials $E,T$ of the same degree and leading coefficients $e,t$,
the program tests $eT-tE\prec E$. The ratio $T/E'$ is then positive
at each root of $E$. It follows, using the known componentwise order
and the same sign test, that the roots of $E,T$ alternate in the
required order.

\begin{theorem}\label{thm:weighted}
Arbitrary nonzero nonnegative weights on the four-deletion patterns
give real-rooted polynomials through row 30 and can fail at row 31.
For the five-deletion patterns the corresponding rows are 15 and 16.
At row 16 let $f=A_{16,\{1,2,3,4,5\}}$ and
$g=A_{16,\{12,13,14,15,16\}}$. There are four critical weights
$w_1<w_2<w_3<w_4$ in $(241,242),(272,273),(463,464),(632,633)$.
On $(w_1,w_2)\cup(w_3,w_4)$ the polynomial $f+wg$ has a single
conjugate pair and 24 simple negative roots. Each endpoint has one
double negative root and 24 simple negative roots. At all other
nonnegative weights it has 26 simple negative roots.
\end{theorem}
\begin{proof}
The integer comparisons above verify the common interlacer for all
the smaller rows, with a single pattern at $k=i$. In row 31 the two
four-deletion extremes have respectively four and six roots to the
left of $-1473/64$, by exact Sturm counts. Both values at this cut
are negative because the degrees are 57, their leading coefficients
are positive, and the cut is not a root. The latter also follows
from the constant coefficients one and the rational-root theorem.
A convex combination cannot cross the cut. If all the combinations
were real-rooted, the number of roots below it would stay constant.
Explicitly, weights $(1,900)$ and $(1,1400)$ each give 55 simple
negative roots and a conjugate pair. For both, the Sturm variation
counts at $-\infty,0$ are $(56,1)$ and the last term is constant.

For five deletions put $H=f'g-fg'$. Its degree is 50, its Sturm
variations at $-\infty,0$ are $(27,23)$, and it is squarefree.
A common root of $f,g$ would be a multiple root of $H$, since
$H'=f''g-fg''$. Hence any real double root $u$ of $f+wg$ has
$u<0$, $H(u)=0$, $w=-f(u)/g(u)$ and second derivative $H'(u)/g(u)\ne0$.
Conversely these conditions with $w\ge0$ give the double root.
For an integer $b$ the sign of $(f+bg)g$ at such $u$ is the sign of
$b-w$. The negative remainder sequence with first two entries $H$
and $(H'(f+bg)g)\bmod H$ gives the following counts.
\begin{center}
\begin{tabular}{lrrrrrrrr}
\toprule
$b$ & 241&242&272&273&463&464&632&633\\
\midrule
$V(-\infty)$ &23&24&24&25&25&26&26&27\\
$V(0)$ &27&26&26&25&25&24&24&23\\
\bottomrule
\end{tabular}
\end{center}
At a root of $H$ the change of variations is the sign of $(f+bg)g$;
the other changes cancel by the remainder relation. The four jumps
of two give one critical weight in each interval and exhaust the
four negative roots. Sample weights $0,250,300,500,650$ give
negative-root counts $26,24,26,24,26$. Degree and sign at infinity
stay fixed, so real root counts can change only at the stated
critical values. Continuity from the all-real side and the nonzero
second derivative complete the classification.
\end{proof}

\section{All-row strips and fixed retention}
\begin{theorem}
For every $k\ge2$, $A_{k,2}\prec A_{k,1}$ and
$A_{k,k-1}\prec A_{k,k-2}$. For fixed deletion sets
$T=\{t_1<\cdots<t_{i+1}\}$ and $S=\{s_1<\cdots<s_i\}$ with
$t_j\le s_j\le t_{j+1}$, one has $A_{k,T}\prec A_{k,S}$.
\end{theorem}
\begin{proof}
For the first strip apply the induction in Lemma~\ref{lem:adjacent}
with $i=1$. Ma and Wang give the other adjacent comparison
and $A_{r,2}\prec D_{3r-3}A_{r-1,0}$. Applying $D_{3r-2}$ to both
sides supplies the required cross comparison. For the other strip
take $i=r-1$. The cross comparison is
$D_{2r}A_{r,r}=A_{r+1,r+1}\prec A_{r,r-2}$, which is also in
\cite{mw}. The row-two comparisons follow from \eqref{eq:rec}.

When $S\subset T$, the two insertions agree up to the unique extra
deletion. The side with fewer deletions receives one more insertion
there, producing strict interlacing. Thereafter every paired insertion
uses lengths differing by one, so the insertion comparison preserves
interlacing. For general alternating positions let $T_-$ drop the
last entry and $T_+$ drop the first. The corresponding roots for $S$
lie between those for $T_-$ and $T_+$ by coordinate monotonicity.
Both extremes strictly interlace $A_{k,T}$ by the subset case. In
increasing order this gives
$\beta^S_j\le\beta^{T_-}_j<\alpha_j<\beta^{T_+}_{j+1}\le\beta^S_{j+1}$,
where $\alpha$ lists the roots of $A_{k,T}$.
\end{proof}

The companion analytic argument compares $P_{k,m}=A_{k,k-m}$ for
adjacent fixed values of $m$ \cite{retained}. It gives, for each fixed
$M$, the eventual chain $P_{k,0}\prec\cdots\prec P_{k,M}$. The
positive fixed-$m$ differences of degrees require both outer roots
as well as interlacing in the bounded part of the negative axis. In
the right endpoint scaling the adjacent-root separation has size
$w_j/j$ at the $j$th root scale $w_j$. In the left endpoint scaling the
same-index displacement tends to $-2/j$. Between those edges, if
$\theta,\psi$ are the arguments of the conjugate Lambert singularity
and of its derivative factor, the adjacent phase difference is
$2\theta-\psi$. The proof in \cite{retained} controls the two moving
transitions as the phase difference approaches $0$ and $\pi$ and
joins them to the indexed endpoint roots. The asymptotic onset is
allowed to depend on $M$. The Gessel--Lin--Zeng conjecture for all
parameters remains open.

\section{Simultaneous interlacing in large rows}
\begin{theorem}
There is an absolute integer $k_0$ such that, for every $k\ge k_0$,
\[
 A_{k,k}\prec A_{k,k-1}\prec\cdots\prec A_{k,1}\prec A_{k,0}.
\]
In particular $A_{k,i}$ has exactly $2k-i-1$ simple negative zeros.
\end{theorem}
\begin{proof}
Write $A=A_{k,i}$ and $B=A_{k,i+1}$. For a real-rooted $A$ with
simple negative roots, it suffices to show
\begin{equation}\label{ratio}
 B(r)/A'(r)>0\qquad(A(r)=0).
\end{equation}
These signs force a zero in each gap and exhaust the degree of $B$.
We start at $i=0$, by the insertion argument of Section 1.

We record the uniform inputs precisely. In the archive,
\emph{small-proportion-full-interlacing} and
\emph{retained-small-proportion-full-interlacing} give absolute
$\varepsilon_1,\varepsilon_2>0$ and strict interlacing of successive
columns within $i\le\varepsilon_1 k$ and within
$k-i\le\varepsilon_2 k$, respectively, for all sufficiently large $k$.
Take $0<2\delta<\min(1,\varepsilon_1,\varepsilon_2)$.
For large $k$ this covers both neighbours of every pair whose first
index lies outside $[\delta k,(1-\delta)k]$.

Inside this interval both ratios $i/k,(i+1)/k$ stay in the compact
interval $[\delta/2,1-\delta/2]$. The two
\emph{interior-deletion} half-interval theorems
(\emph{left-half-interval} and \emph{right-half-interval}) supply
$0<m<M$, independent of the column, and simple roots interlaced from
their respective ends on $(-\infty,-M]$ and $[-m,0)$.
The transition estimate in \emph{interior-deletion-square-root-transition}
after (15) only needs the derivative on the segment between the
paired roots. There (14) gives $\Phi_s=j+o(1)$, hence the normalized
derivative is $\pi c(a_*)(-1)^j+o(1)$ uniformly.
By \emph{interior-circle-interlacing}, \eqref{ratio} holds on
$[-2M,-m/2]$ and there are linearly many roots of $A$ in the interiors
of both $[-2M,-M]$ and $[-m,-m/2]$.

If $r<-2M$ is the $j$th root from the left, its next neighbour
is still in the left half-interval. Exactly $j-1$ roots of $B$
precede it, so $B(r)$ and $A'(r)$ both have sign $(-1)^{\deg A-j}$.
For $r>-m/2$ counted $j$th from the right, the overlap likewise
keeps the next root in the right half-interval, and both signs are
$(-1)^{j-1}$. No phase origins need to be identified between the
three expansions. Taking the maximum of the finitely many onsets,
then inducting on $i$, proves the assertion.
\end{proof}
The finite verification through row 25 does not bound $k_0$.

\section{Fixed time and the first five columns}
Set $n=2k-i$, $m=k-i$ and $T_{n,m}=A_{n-m,n-2m}$.
At fixed $n$ an increase of $m$ decreases $k$.
\begin{theorem}
For $n\ge1$ and $0\le m\le\min(4,\lfloor n/2\rfloor)$,
$T_{n,m}$ has $n-1$ simple negative roots. For successive admissible
$m$ these roots move strictly left and alternate. In particular,
$A_{k,k-3}$ and $A_{k,k-4}$ have simple negative roots for every
$k\ge3$ and $k\ge4$, respectively.
\end{theorem}
\begin{proof}
Here are the transfer and certificate details needed to use the
companion lemmas. Set $D=q(q-1)$ and $F_0=G_0=q$. With primes
denoting $q$ derivatives, take
\[
 F_{j+1}=qD G_j',\qquad G_{j+1}=F_{j+1}+zD F_j'.
\]
Put $f_{j,m}=(-1)^j q^{m-j-1}[z^m]F_j$ and define $g$ from $G$
in the same way. Differentiating, with $J_aP=(1-q)(aP+qP')$, gives
\[
 f_{j+1,m}=J_{j+1-m}g_{j,m},\qquad
 g_{j+1,m}=f_{j+1,m}+J_{j+2-m}f_{j,m-1}.
\]
Outside the index ranges the terms vanish. The insertion identity gives
\[
 f_{j,m}=(-1)^{j-1}(1-q)q^{j-1}T_{j,m}((q-1)/q),\qquad j\ge1.
\]
Thus the interior roots are to be compared on $0<q<1$.

In the following references the prefix is \emph{diagonal-}.
The cubic induction in \emph{third-retained}, (1)--(2), starts
at time 20 by Sturm signs of the corrected variance bound and
discriminant. Two root-crossing counts give the result for $k\ge19$,
with $3\le k\le18$ covered by Section 1. The quartic induction in
\emph{fourth-retained}, (1)--(15), starts at time 160. After the common factor $1-q$ is removed, the initial
binary quartic has nonzero discriminant for every real $q$ and four
real projective roots at $q=0$. Counting projectively keeps the count
valid through zeros of the leading coefficient. The crossing argument
now covers $k\ge158$. In the remaining range $4\le k\le157$ the
integer evaluations in the quartic certificate give $k+3$ sign changes,
including the endpoint signs.

For the ordering, use the four comparison recurrences of
\emph{turan-transfer} restricted to $m\le4$. The first three steps are
in \emph{second-newton}. For $7\le j\le160$ integer subdivision certifies positivity of
$(f_{j,3}g_{j,3}-f_{j,2}g_{j,4})/(1-q)^2$,
giving the required comparison at the next time. For $j\ge161$
the ordering of the interior roots of $g_{j,4}$ and $g_{j,3}$ follows
directly from (3) of \emph{fourth-adjacent}. The companion proves in particular
$g_{j,2}g_{j,4}<3g_{j,3}^2/4$ for $j\ge7$ and real $q\ne1$.
The other comparisons then follow by the stated recurrences.
The map $q\mapsto(q-1)/q$ is strictly increasing, giving the asserted
direction in $T$.
\end{proof}

\subsection*{A sharp endpoint test}
Let $\gamma\ge0$, $p_j=1+\gamma j$, $\delta=y\partial_y$ and set
\[
 B_0=B_1=1,\quad C_j=(p_j-\delta)B_j,\quad
 B_n=(p_{n-1}-\delta)(B_{n-1}+yC_{n-2})\quad(n\ge2).
\]
The endpoints $\gamma=1,2$ encode respectively the leading
coefficients of $T_{n,m}$ and the values $T_{n,m}(1)$ as coefficients
of $y^m$ (see \emph{diagonal-endpoint-sharp-threshold}, (3)--(6)).
\begin{theorem}
All $B_n$ have degree $\lfloor n/2\rfloor$ and simple negative
roots simultaneously if and only if $\gamma\ge1/2$.
\end{theorem}
\begin{proof}
For $\gamma\ge1/2$ all coefficients through that degree are positive
by induction. Write $W_j=t^{p_j}B_j(-1/t)$, $L=t^\gamma\partial_t$.
Then $W_n=tL(W_{n-1}-LW_{n-2})$ and
$R_n=W_n/(LW_{n-1})=tB_n(-1/t)/C_{n-1}(-1/t)$.
We induct on the simple positive roots of $W_n$ and the property
that $R_n$ maps the upper half-plane into itself, starting with $R_1=t$.
Put $G=W_{n-1}$, $H=LW_{n-2}$, $d=p_{n-1}-\lfloor(n-1)/2\rfloor$.
The proper rational function $H/G=1/R_{n-1}$ has simple poles at
nonnegative real points with positive residues, since its imaginary
part is negative in the upper half-plane. The residue $b_0$ at zero
is positive precisely for even $n$, by the degrees.

The logarithmic derivative $G'/G=d/t+\sum_{r>0:G(r)=0}1/(t-r)$
decreases between poles. Each consecutive pair of poles gives
one positive zero $\rho$ of $G'$, exhausting the degree of $C_{n-1}$.
At each such zero the residue of $H'/G'$ is
$(H/G)'(\rho)G(\rho)/G''(\rho)>0$.
At zero it is $b_0(1-1/d)$, positive for even $n$ since then $d>1$.
The quotient is $O(1/t)$ at infinity. Hence $R_n=t-tH'/G'$ has
slope one at infinity and negative residues at the positive poles,
so it has the mapping property and increases strictly between poles.
Its value at zero is negative for even $n$ and zero for odd $n$.
Counting one root between successive positive poles, one after the
last and for even $n$ one before the first gives the required count
(the pole-free case $n=2$ gives one directly).

For $\gamma<1/2$ take the first $r\ge1$ with $p_{2r-1}\le r$.
Up to time $2r-1$ the same argument applies, using $d>0$ and
$d>1$ at the even steps. Now
\[
 [y^r]B_{2r}=(p_{2r-1}-r)(p_{2r-2}-r+1)[y^{r-1}]B_{2r-2}\le0.
\]
Either the degree drops or the positive constant term forces a
positive root.
\end{proof}

\section{Independent and merged markers}
The following multiaffine refinement in $\mathbf X$ uses subsets
$S$ of $[n-1]$ without consecutive entries and arbitrary $I\subseteq[n-1]$:
\[
 P_n(\mathbf X,y)=\sum_{I,S} X^I y^{|S|}
 \prod_{j=1}^n(2j-1-|I\cap[j-1]|-|S\cap[j-1]|).
\]
The binary path identity (\emph{diagonal-binary-paths}) gives
$P_n(X,\ldots,X,y)=\sum_m T_{n,m}(1+X)y^m$.
At $n=14$, set $X_1=1$, $X_2=u$, $X_3=v$, $X_4=\cdots=X_{13}=-1$
and $y=-27$. For the resulting $a+bu+cv+duv$, the value matrix
with $u,v=0,1$ is
\[
 \begin{pmatrix}52615805814&105245466574\\90791203440&181619787448\end{pmatrix}.
\]
Direct multiplication gives $bc-ad=-708901486168808112$.
With $u=\mathrm i$, $v=-(a+b\mathrm i)/(c+d\mathrm i)$ has positive
imaginary part. The other variables can be perturbed into the upper
half-plane while solving for $v$ continuously. Thus stability fails.

\begin{theorem}
For $1\le j\le15$ the merged form
$\mathcal H_j(X,Y,Z)=X\sum_m Y^{2j-m}T_{j,m}(X/Y)Z^m$
is real stable.
\end{theorem}
\begin{proof}
We have $\mathcal H_j(q-1,q,z)=F_j(q,z)$. The hyperbolicity
reduction of \emph{diagonal-two-step-reduction} uses direction
$(1,1,0)$ and homogeneity to reduce to real-rootedness in $q$
for every real $z$. The positive orthant is in the same nonvanishing
component, by nonnegative coefficients, so G{\aa}rding's theorem
applies (\href{https://arxiv.org/abs/0912.5220}{Harvey--Lawson},
Corollary 2.7 and Theorem 2.9). The case $z\le0$ is proved in
\emph{interior-imaginary-axis}.

For $n=2l+1\le13$, let $f=q^{-l}F_n'$, $h=q^{-l}(DF_{n-1}')'$,
$d=3l+2$. These polynomials have degrees $d,d-1$ in $q$ and at
most $l$ in $z$, by the recurrence. Form the coefficient matrix of
$(f(x)h(y)-f(y)h(x))/(x-y)$ on powers $0,\ldots,d-1$.
Its determinant has degree at most $M=2ld$. The exact checker evaluates
it at $0,\ldots,M$, interpolates by forward differences, and checks
positive definiteness at 1 by leading principal minors. Removing
the power of $z$ leaves a polynomial $P$ of degree $b$. Both
$P(1+t)$ and $(1+t)^bP(1/(1+t))$ have strictly positive coefficients.
The pairs (removed order, remaining degree) in increasing $n$ are
$(0,0),(2,6),(6,20),(12,42),(20,72),(30,110),(42,156)$.

The matrix therefore stays positive definite on $z>0$.
Evaluating its kernel at $(\bar r,r)$ rules out nonreal roots of $f$,
and the diagonal gives $f'(r)h(r)>0$ at every root.
Thus $h/f$ has strictly positive residues. For $g=f+zh=q^{-l}G_n'$,
$g/f$ has strictly negative imaginary part in the upper half-plane,
and $q+zf/g$ has positive imaginary part there. Both $g$ and $qg+zf$
are real-rooted. The recurrence gives real-rootedness of $F_{n+1}$
and $G_{n+1}$, then of $F_{n+2}$ by Rolle's theorem. Starting with
$\mathcal H_1=XY^2$ covers the claimed range. Setting $Y=1$, dividing out $X$ and translating $X$ by one
recovers the merged position polynomial and preserves stability.
Higher times remain open.
\end{proof}

\paragraph{Reproduction.}
The first two commands below concern version 1. The other six command lines cover the main new certificates.
\begin{verbatim}
python3 -B verify.py
python3 -B verify_four_deletions.py --maximum 47 --seconds 600
python3 -B check_diagonal_cubic.py --time 20
python3 -B check_diagonal_quartic.py
python3 -B check_second_newton.py
python3 -B check_fourth_adjacent.py
python3 -B check_diagonal_binary_paths.py
python3 -B check_diagonal_bezout.py
\end{verbatim}
Check that the second run reports row 47. The versioned companion includes the
proof of the fixed-retention theorem and the root-location lemmas.
\paragraph{Authorship and review.}
Chengyi Fang directed the MathLab project. AI systems developed the arguments,
software and text and performed internal adversarial reviews.
The sponsor has not independently verified the proofs. This preprint has
not undergone external peer review.

\end{document}